\documentclass[11pt,reqno]{amsart}
\usepackage[paper=a4paper,top=23mm,bottom=22mm,left=28mm,right=28mm,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{booktabs,array,enumitem}

\usepackage{graphicx}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Integral Homology Realization in Nonorientable Nine-Manifolds},pdfauthor={Chunqing Liu and Chuyu Liu}}
\allowdisplaybreaks[2]
\AtBeginDocument{\lefthyphenmin=3\righthyphenmin=3\hyphenpenalty=900\widowpenalty=10000\clubpenalty=10000}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\Sq}{\operatorname{Sq}}
\newcommand{\PP}{\mathcal P^1}
\newcommand{\Tht}{\operatorname{Th}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\R}{\mathbb R}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\BSO}{\operatorname{BSO}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\Oo}{\mathcal O}
\newcommand{\f}{\mathbb F_2}
\newcommand{\one}{\underline{\R}}
\newcommand{\cin}{\mathbin{\cap}}
\newcommand{\Zl}{\Z_w}

\newcommand{\dd}{\mathrm d}
\title[Integral homology in nonorientable nine-manifolds]{Integral Homology Realization in Nonorientable Nine-Manifolds}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{29 December 2026}
\begin{document}
\begin{abstract}
Every class in the ordinary integral homology group $H_6(X;\Z)$ of a
closed connected nonorientable smooth nine-manifold $X$ is represented by
an embedded closed oriented smooth six-manifold. We keep the Poincar\'e dual
of the prescribed class fixed in the twisted Pontryagin--Thom construction.
On the oriented determinant circle bundle the two obstruction equations
have a common integral solution. Its fiber integral descends to the
required normal coordinate after a two-torsion correction. We use the
ten-dimensional torsion-$\mathrm{Spin}^c$ identity of Crowley, Grant and
Upmeier and give a second proof by Thom-space methods. Together with the
known nonrealizable integral seven-class of Grant, Jung and Schutte in a
nonorientable ten-manifold, the result makes ten the least ambient dimension
in which embedded realization of a positive-codimension integral class can
fail on a closed nonorientable smooth manifold.
\end{abstract}
\maketitle

\section{The realization problem}

For a closed smooth manifold $X^m$ call $z\in H_q(X;\Z)$
\emph{realized} if there is a smooth embedding $i:N^q\hookrightarrow X$
of a closed oriented manifold with $i_*[N]=z$. We allow $N$ to be
disconnected and include the empty source.

\begin{mainthm}\label{th:main}
Let $X$ be a closed connected nonorientable smooth nine-manifold.
For every $z\in H_6(X;\Z)$ there is a closed oriented smooth
six-manifold $N$ and a smooth embedding $i:N\hookrightarrow X$ with
$i_*[N]=z$, including when $z$ is torsion. The source may be disconnected
or empty.

More generally, for each $m<10$, every integral homology class of
positive codimension in any closed nonorientable smooth $m$-manifold
(possibly disconnected) admits such an embedded oriented representative.
For the closed connected nonorientable smooth manifold
\begin{equation}
 X_{10}=\big((S^7/C_3)\times(S^3/C_3)\big)\mathbin{\#}\RP^{10},
\end{equation}
there is a nonrealizable class of exact order three in $H_7(X_{10};\Z)$,
as found by Grant, Jung and Schutte. Consequently ten is the least dimension of a closed nonorientable smooth
manifold with a nonrealizable integral class of positive codimension.
\end{mainthm}

In their study of Thom's realization problem \cite{Thom}, Grant, Jung and
Schutte locate the first possible failure in codimension three
\cite[Remark~6.6]{GJS}. In our notation $(q,m)$ records the homology degree
and the ambient dimension. The two possibilities are $(6,9)$ and $(7,10)$.
Their Example~6.5 supplies the seven-class in dimension ten. The authors
credit Oliver Wang with suggesting the connected sum. In version~2,
Question~6.7 literally asks about $q=3$ in dimension nine. Remark~6.6 and
Grant's account \cite{GrantMO} identify $q=6$ as the outstanding case.
Theorem~\ref{th:main} settles both readings for ordinary integral homology.
The question about multiples with arbitrary local coefficients is posed
separately in \cite[Question~6.8]{GJS}.

Crowley, Grant and Upmeier establish the oriented six-dimensional
realization theorem and the ten-dimensional identity for
torsion-$\mathrm{Spin}^c$ manifolds \cite[Theorems~1.1 and~1.3]{CGU}.
In Section~\ref{sec:coordinates} we compare two integral Thom coordinates
over the fixed orientation classifier. In Section~\ref{sec:circle} we find
the second coordinate on the determinant circle bundle and descend it while
retaining the first. Readers using the identity of \cite[Theorem~1.3]{CGU}
may pass directly from Section~\ref{sec:coordinates} to
Section~\ref{sec:circle}. Sections~\ref{sec:detector} and~\ref{sec:wu}
give an independent proof of that identity.

Let $w=w_1(TX)$ and $L=\Oo_X=\Z_w$. For any sign character $s$ use
$\Z_s$ for the corresponding integral lattice. Its tensor square
is canonically trivial, via $e\otimes e\mapsto 1$ for either generator
$e$. Write $\rho_p$ for reduction mod $p$, with the induced coefficient
system understood. At two every such system becomes canonically
constant. At three the first reduced power $\PP_s$ is defined on
the anti-invariant summand on the sign cover.
Use the convention $\PD_X^{-1}\alpha=\alpha\cin[X]$, where $[X]$ is
the canonical fundamental class with orientation coefficients.
In the local Thom cap calculation we order the normal directions first.
The connecting map $\beta_{\Z}$ uses multiplication by two on $\Z$.
We write $\beta_3$ for the analogous integral boundary at three and
add the coefficient system as a subscript for a twisted boundary.
The integral normal class is $p_1(\nu)=-c_2(\nu\otimes_{\R}\mathbb C)$,
including when $\nu$ has a nontrivial orientation character.

\begin{proposition}\label{th:pair}
Let $X$ be a closed connected smooth nine-manifold, $w=w_1(TX)$ and
$L=\Oo_X$. Fix $z\in H_6(X;\Z)$ and $\eta\in H^7(X;L)$, and put
$\alpha=\PD_X z\in H^3(X;L)$, $a=\rho_2\alpha$. There exist a closed
oriented smooth six-manifold $N$ and a smooth embedding $i:N\hookrightarrow X$
satisfying
\begin{equation}
 i_*[N]=z,\qquad i_*(p_1(\nu_i)\cin[N])=\eta\cin[X]
\end{equation}
if and only if
\begin{align}
 \rho_3\eta&=\PP_w(\rho_3\alpha),\label{eq:T}\\
 (\Sq^2+w^2)\rho_2\eta&=\Sq^4\Sq^2 a+w a\Sq^2 a.\label{eq:B}
\end{align}
For every prescribed $\alpha$ there is at least one integral solution
$\eta$ of these equations.
\end{proposition}

For $w=0$, these are the congruences of \cite[Theorems~1.2(b) and~3.6]{CGU}
for untwisted rank three. Here both integral coordinates are prescribed in
the orientation system of $X$. To produce a suitable $\eta$ we use the
section and fiber integral of an eight-class on an oriented circle bundle.
The section detects part of the mod-three condition. The correction to the
fiber integral is $(\beta_{\Z}w)^2\alpha$.

\section{Two coordinates on the Thom space}\label{sec:coordinates}

\subsection{The fixed base}
Let \(D=C_2\), \(B=BD\), and denote the universal sign character by
\(s\). We write \(s\) also for its pullback.
For each rank \(r\), let \(G_r^+\) be the oriented Grassmannian in
\(\R^{12}\), \(E_r\) its tautological oriented bundle, and \(Z_r=\Tht(E_r)\)
its pointed Thom space. Orientation reversal acts on the same vectors
in the opposite oriented plane. Put
\begin{equation}
 A_r=ED\times_D G_r^+,\qquad
 T_r=ED\times_D Z_r\xrightarrow{p} B.
\end{equation}
The section at infinity is denoted by \(\sigma\).
Over \(A_r\) the descended bundle \(\gamma_r\) has determinant sign
\(s\), with the isomorphism furnished by the chosen orientation upstairs.
The Stiefel space of \(r\)-frames is \((11-r)\)-connected, by the
successive sphere fibrations. Thus the usual stable cohomology of
\(BSO(r)\) applies to the base of the marked fiber in every degree
needed below, namely through degree \(9-r\). A normal bundle of
rank \(r\) on a source of dimension at most \(9-r\) is likewise
classified in this finite model,
with its specified orientation covering. One can use either cellular
lifting or a generic fiberwise monomorphism into the trivial bundle of
rank \(12\).

By the Thom isomorphism with orientation coefficients there are classes
\begin{equation}
 U\in H^r(T_r,\sigma B;\Z_s),\qquad
 V=p_1(\gamma_r)U\in H^{r+4}(T_r,\sigma B;\Z_s).
\end{equation}
In this notation multiplication by a base class is performed in the
disk and sphere bundle pair. Indeed collapsing the sphere fibers,
and then the infinity section, identifies the relative Thom quotient.
The zero section $A_r\subset T_r$ has a supported Thom class
\[
 U_{\mathrm{supp}}\in H^r(T_r,T_r\setminus A_r;\Z_s).
\]
Excision identifies it with the normal Thom class in the vector bundle
chart. Its image under the map of pairs induced by
$\sigma B\subset T_r\setminus A_r$ is $U$. The complement contracts
fiberwise to $\sigma B$. We normalize the class using a positive normal
disk and the matching generator of the sign lattice.

Fix once and for all \(b:X\to B\) classifying the actual sign system
\(\Zl\), together with an identification \(b^*\Z_s=\Zl\).
By a lift we mean a map \(h:X\to T_r\) with \(ph=b\).
For such a lift there is a smooth embedded submanifold with readings
\begin{equation}\label{eq:pt}
       i_*[N]=h^*U\cin[X],\qquad
       i_*(p_1(\nu_i)\cin[N])=h^*V\cin[X].
\end{equation}
In \eqref{eq:pt}, $h^*U$ and $h^*V$ denote the pullbacks of the images
of the relative classes in absolute cohomology.

For details take the smooth double covering of \(X\) associated to
\(b\). A lift is the same as an equivariant map of that covering to
\(Z_r\). The target near the zero section is an open set of the smooth
total space \(E_r\). In the quotient bundle over \(X\), use smooth
approximation of sections in this chart and then transversality to the
zero subbundle \cite{Hirsch}. The original zero preimage is compact. Use a smaller
open neighborhood of it with closure in the chart, and a perturbation
supported in a slightly larger such neighborhood. On the compact shell
between them the section stays away from the zero subbundle under a
sufficiently small perturbation. These operations can be performed in
local bundle charts with cutoffs, and all homotopies are through sections.
Thus the base map stays equal to \(b\), and both pulled-back classes
remain unchanged. The transverse inverse image \(N\) is closed and smooth
and its normal bundle is the pullback of \(\gamma_r\) along the
zero-section value. The specified determinant gives
\(\Oo_N\simeq i^*\Oo_X\otimes i^*\Zl\simeq\Z\).
Write $h$ for the transverse representative, so $N=h^{-1}(A_r)$ and
$h$ is a map of pairs $(X,X\setminus N)\to(T_r,T_r\setminus A_r)$.
Put $U_N=h^*U_{\mathrm{supp}}\in H^r(X,X\setminus N;L)$. On a small
normal disk $D_n^r$ centered at $n\in N$, with boundary $S_n^{r-1}$,
choose the local generator of $L$ to match the normal orientation. Then
\[
 \big\langle U_N|_{(D_n^r,S_n^{r-1})},[D_n^r,S_n^{r-1}]\big\rangle=1.
\]
The absolute image of $U_N$ is $h^*U$. Capping it with $[X]$ and using
excision in a tubular neighborhood gives $i_*[N]$.

Multiplication by the normal \(p_1\) in the same
neighborhood and the cap projection formula give the second identity.
These are identities of integral classes with local coefficients.
Figure~\ref{fig:normal-disk} shows the local normal disk in rank three.

\begin{figure}[!htb]
\centering
\includegraphics[width=150mm]{figures/Fig-1-Nine-Dimensional-Realization.pdf}
\caption[The transverse inverse image in rank three]{Only $x_1,v_1$ vary in the left-hand slice through $n\in N=h^{-1}(A_3)$.
The marked segment is a diameter of the normal three-disk at right.
With the generator of $L_n$ chosen to match the ordered normal frame, the supported
class $U_N=h^*U_{\mathrm{supp}}$ satisfies
$\langle U_N|_{(D_n^3,S_n^2)},[D_n^3,S_n^2]\rangle=1$.
Its absolute image is $h^*U$. When $h^*U=\PD_X z$, excision gives $i_*[N]=z$.}
\label{fig:normal-disk}
\end{figure}

Conversely, the chosen identification for an embedding specifies the
orientation covering of its normal planes. Classify the planes equivariantly
over the inverse image of \(N\) in the double cover, and apply equivariant
tubular collapse. The resulting map to \(Z_r\) descends to a lift and has
the same two supported Thom readings. The parametrized Pontryagin--Thom correspondence and the criterion for its
primary class are due to Grant, Jung and Schutte
\cite[Theorems~4.9 and~4.11]{GJS}. Formula~\eqref{eq:pt} also identifies
the normal $p_1$ coordinate for the same embedding.

\subsection{The integral normalization in rank three}
The restriction to the orientation cover and the reduction modulo two
together determine the integral normal coordinate.

\begin{lemma}\label{lem:normalised}
Let $\lambda_3$ be the universal plane on $G=G_3(\R^{12})$ and
$q:G^+\to G$ its orientation cover. Put
$p:S(q^*\lambda_3)\to G^+$ and let $\zeta$ be the oriented orthogonal
two-plane complement of the unit vector. There is a unique
$P\in H^4(G;\Z)$ with
\begin{equation}
 (qp)^*P=e(\zeta)^2,\qquad \rho_2 P=w_2(\lambda_3)^2 .
\end{equation}
It equals $-c_2(\lambda_3\otimes_{\R}\mathbb C)$.
\end{lemma}
\begin{proof}
The complexification formula gives such a class. Its mod-two reduction
is $w_4(\lambda_3\oplus\lambda_3)=w_2(\lambda_3)^2$.
After pullback along $qp$ the oriented two-plane is a complex line
with first Chern class $e(\zeta)$, so the two nontrivial roots of the
complexification are $e(\zeta)$ and $-e(\zeta)$.

In detail, the space $S(q^*\lambda_3)$ projects to
$G_2^+(\R^{12})$ by remembering $\zeta$. The fiber is $S^9$, the
unit sphere in the complementary ten-plane. Hence in degree four
the total space has infinite cyclic integral cohomology generated
by $e(\zeta)^2$, by comparison with $BSO(2)$. The base $G^+$ is
simply connected by the Stiefel fibration. Also $H^2(G^+;\Z)=0$,
since $\pi_2G^+=\pi_1 SO(3)=\Z/2$. Thus the Gysin sequence for $p$
identifies its degree-four pullback with an isomorphism. In particular
$H^4(G^+;\Z)$ has no two-torsion.
If two proposed classes differ by $d$, then $q^*d=0$ and $d=2h$
by the coefficient sequence. Now $q^*h=0$. Integral transfer gives
$d=2h=0$. This proves uniqueness.
\end{proof}

The Borel space $A_3$ maps to $G$ with contractible fiber $ED$,
so the same test determines the class used in $V$ on $A_3$.
In particular its restriction to $G^+$ is primitive. Reduction at
two alone would not specify that primitive, while marked integral
restriction alone could miss a class killed by transfer.

\subsection{The universal operations}
For a pair over \(B\) the pullback to the sign double cover identifies
signed mod-three cohomology with the anti-invariant summand of ordinary
cohomology. The idempotents are \((1\pm\iota^*)/2\), where \(\iota\)
is the nontrivial deck transformation. The identification follows
already on relative cochains. Ordinary \(\PP\) is additive and natural,
hence acts on either summand. This also proves the Cartan formula with
characters added. For the relative Thom class we have
\begin{equation}\label{eq:thomthree}
                  \PP_s\rho_3 U=\rho_3 V.
\end{equation}
After passage to the cover this is the first mod-three Thom identity.
On an oriented two-plane the Euler class \(e\) gives
\(\PP U=U^3=e^2 U\). Splitting into oriented two-planes, with an extra
trivial line for odd rank, gives the sum of their squares, which is
\(p_1\). For clarity, on the universal oriented $r$-plane restriction to the
rotation torus is injective in degree four at the prime three.
The degree-four classes on $BSO(r)$ are generated by $p_1$ for $r\ge3$ and, in
rank four, also the Euler class. Their distinct restrictions are the
sum of the squared roots and the product of the two roots.
The universal identity pulls back to any oriented plane bundle,
including the high-rank normal bundles used later.

In rank three put \(a_0=\rho_2U\), \(x=w_2(\gamma_3)\),
\(y=w_3(\gamma_3)\). The mod-two Thom formula \cite{MS}, the identity
\(\rho_2p_1=x^2\), and \(\Sq^1x=sx+y\) give
\begin{align}
 (\Sq^2+s^2)(x^2a_0)&=(y^2+x^3)a_0,\\
 \Sq^4\Sq^2a_0&=(sxy+y^2+x^3)a_0,\qquad
 s a_0\Sq^2a_0=sxy a_0 .
\end{align}
The last equality uses \(a_0^2=y a_0\). These equations hold with
supports. In particular both relations are necessary in Proposition~\ref{th:pair}.

\subsection{The comparison spaces}
Write \(K_s(n)=ED\times_D K(\Z,n)\) with the sign action and
\(K_{s,3}(n)\) for its mod-three version, both with the zero section.
For a CW pair over \(B\), relative cohomology with these coefficients
classifies maps over \(B\) taking the subspace to zero, up to homotopy
over \(B\) relative to that subspace. For example, on the induced
cover one uses equivariant maps to a simplicial abelian
Eilenberg--Mac Lane model. Its single nonvanishing homotopy group
gives exactly the cellular cochain group with the specified sign
action and the cochain coboundary for changing a homotopy. This
description includes prescribed representatives on a fixed base.

The two path constructions record nullhomotopies of the mod-three and
mod-two obstructions, respectively. In rank three the construction on one
oriented fiber is the comparison of \cite[Lemma~3.4 and Theorem~3.6]{CGU}.
We form it over $B$ to retain the sign action.

For \(r=3,4\) start with \(K_s(r)\times_B K_s(r+4)\), with tautological
classes \(u,v\). Represent
\(\PP_s\rho_3u-\rho_3v\) by a map over \(B\) to \(K_{s,3}(r+4)\)
sending the product zero section to zero. Form \(P_r\) by adjoining
a path in the target fiber from this value to zero. For \(r=3\)
form \(Q_3\) over \(P_3\) by adjoining a null path for the ordinary
mod-two class
\begin{equation}
  \kappa=(\Sq^2+s^2)\rho_2v+
      \Sq^4\Sq^2\rho_2u+s(\rho_2u)\Sq^2\rho_2u
          \ \in H^9(P_3;\f).
\end{equation}
The projection $q_3:Q_3\to P_3$ forgets this second path and has
fiber $\Omega K(\F_2,9)\simeq K(\F_2,8)$. The class and the
representing map can be taken relative to the
distinguished section. Define \(Q_4=P_4\), and \(Q_r=K_s(r)\)
for \(r\ge5\). These spaces are fibrations over \(B\) with sections.
For relative representability one may take the equivariant CW
models on the cover and their associated bundles over $B$. The action
on $ED$ is free, including over all the cells of the distinguished
section. Using the indicated mapping path construction gives
fibrations with these relative homotopy types. Equivalently the zero sections
split restriction on cohomology, so each of the displayed classes
vanishing on the section has a unique relative preimage. Based models
with a section cofibration can be taken throughout, for instance by a
fiberwise mapping cylinder at the section.

The class \(U\), together with \(V\) when \(r=3,4\), defines a map
\begin{equation}\label{eq:comparison}
                           j_r:T_r\longrightarrow Q_r
\end{equation}
over \(B\), preserving the distinguished sections. Indeed the relative
vanishings just proved supply the required nullhomotopies. The next
calculation works for every such choice.

\subsection{The nine-dimensional range}\label{sec:range}
\begin{lemma}\label{lem:nine}
For $3\le r\le8$ and $b_0\in B$, the restriction
$j_{r,b_0}:(T_r)_{b_0}\to(Q_r)_{b_0}$ is a $9$-connected map of
simply connected spaces. Thus each of its homotopy fibers is $8$-connected.
\end{lemma}

\begin{proof}
Mark the fiber and write \(u,v\) for its integral coordinates, also
using their letters for reductions when the field is specified.
We need cohomology isomorphisms in degrees below nine and an injection
in degree nine. We record the positive-degree cohomology groups in this range.
The Eilenberg--Mac Lane computations use the low-degree cases of the
Cartan--Serre calculation \cite{Cartan,Serre}. On the Thom side we use
\begin{equation}
 H^*(BSO(r);\f)=\f[w_2,\ldots,w_r].
\end{equation}
At odd primes we use the polynomial generators \(p_j\) and, in even rank,
the Euler class, omitting the top Pontryagin class which is the square
of the Euler class.

In ranks three and four the first path construction over the \(u\)
coordinate has fiber \mbox{$K(\Z,r+4)$}. This follows by taking the homotopy
fiber of reduction on \mbox{$K(\Z,r+4)$}, whose only homotopy group is
\(3\Z\) in degree \(r+4\). Its integral transgression is, up to sign,
\(\beta_3\PP\rho_3u\) by the coefficient sequence.
Indeed the homotopy pullback defining this space may be formed
by first expressing reduction as the homotopy fiber of the integral
Bockstein. The resulting path construction is over the $u$ space
and has classifying map equal to the indicated composite. Thus at primes
other than three the two projections \(u,v\) give the cohomology
of the product through degree nine. At three, the transgression of
the fiber generator is the nonzero class
\(\rho_3\beta_3\PP u\) of degree \(r+5\).
Indeed the positive classes of the \(u\) space through degree nine are
\begin{equation}
 \begin{array}{c|l}
 r=3 & u,\ \PP u,\ \rho_3\beta_3\PP u\\
 r=4 & u,\ u^2,\ \PP u,\ \rho_3\beta_3\PP u .
 \end{array}
\end{equation}
Nonvanishing of the Bockstein entry in each row also follows from
the computation on $L_7\times L_3$ in Section~\ref{sec:threshold}.
For rank four take the exterior product of its integral three-class
with the generator of $H^1(S^1;\Z)$. Cartan and the Bockstein rule
give the same nonzero test multiplied by this generator.
There are no additional fiber classes or mixed terms to consider
through degree nine. Consequently only the last class in each line
is lost from the base, and the surviving \(\PP u\) equals the
restriction of \(v\) mod three. In rank three the second path construction
has fiber \(K(\f,8)\), which does not change odd-primary cohomology.
The odd-primary lists for \(Q_r\) are therefore \(u,v\) in rank three
and \(u,u^2,v\) in rank four. Their Thom images are \(U,V\), respectively
\(U,eU,V\), where \(e\) is the Euler class of the oriented four-plane.
They form bases in this range. The same lists at primes greater than
three follow directly from the product, since the first positive reduced
power then raises degree by at least eight.

At two, on the rank-three fiber of \(P_3\) the list is
\begin{equation}
\begin{array}{c|c}
 \text{degree}& \text{basis}\\ \hline
 3&u\\
 5&\Sq^2u\\
 6&u^2\\
 7&v\\
 8&u\Sq^2u\\
 9&u^3,\ \Sq^4\Sq^2u,\ \Sq^2v .
\end{array}
\end{equation}
The \(K(\f,8)\) generator transgresses to
\(\Sq^4\Sq^2u+\Sq^2v\), and its first square transgresses to the first
square of that sum. The latter has nonzero \(\Sq^3v\) component on the
\(K(\Z,7)\) axis, since \(v\) there is three times a generator.
No earlier differential can have hit that degree-ten target
from a degree-one base class. More explicitly this is the pullback
of the path fibration of \(K(\f,9)\), in which the two transgressions
are the fundamental class and its first square. There are no mixed
positive terms of total degree at most nine. Thus in degree nine of
\(Q_3\) we may retain \(u^3,\Sq^4\Sq^2u\). Their images are
\(y^2U,(x^3+y^2)U\), independent in \(H^9(Z_3;\f)\). In degrees
three through eight the successive nonzero images are
\(U,xU,yU,x^2U,xyU\). This proves the claim in rank three.

In rank four the mod-two list for \(Q_4\) consists of
\(u,\Sq^2u,\Sq^3u,u^2,v\), in degrees \(4,6,7,8,8\).
Their images are \(U,w_2U,w_3U,w_4U,w_2^2U\).
In degree nine the map from zero to the span of \(w_2w_3U\)
is injective. This distinction matters at the endpoint.

For \(r\ge5\) the range is at most \(r+4\). Through \(r+3\)
the additional mod-two classes after \(u\) are
\(\Sq^2u,\Sq^3u\), giving \(w_2U,w_3U\), and at odd primes
there are no further classes. Degree \(r+4\) occurs only for
\(r=5\). The only additional generators in the domain of the
cohomology map are \(\Sq^4u\) at two and \(\PP u\) at three.
Their images \(w_4U\) and \(p_1U\) are nonzero. This completes
the comparisons at every prime.

The homology groups involved are finitely generated in each
degree. On the Thom side the Grassmannian is finite. On the other side
the successive fibers just described and the base Eilenberg--Mac Lane
spaces have finitely generated homology, as follows directly from the
iterated bar construction. Begin with $K(\Z,1)=S^1$ or the bar
construction of a finite cyclic group, which has finitely many
simplices in each degree. Use topological abelian group models at
each subsequent classifying-space step. The bar filtration gives
an integral first-quadrant spectral sequence with entries
$H_q(G^p;\Z)$ before division by degeneracies. The K\"unneth formula
shows that these are finitely generated whenever $G$ has degreewise
finitely generated homology, and only finitely many terms affect
each total degree. This proves the assertion by induction.
The simply connected bases of the path constructions give the same
conclusion for their total spaces by the integral Serre spectral sequence. Apply the long exact sequence to the mapping cylinder
pair of the fiber map. Relative cohomology over every prime field
vanishes through degree nine. The universal coefficient theorem and finite
generation now force relative integral homology to vanish in the same
degrees. Both spaces are simply connected, so relative Hurewicz,
applied successively up to degree nine, proves the lemma.
\end{proof}

\begin{proposition}\label{prop:adequate}
Let $X$ be a closed smooth $m$-manifold, $3\le r\le8$ and
$r\le m\le9$. Use $w=w_1(TX)$ and $L=\Oo_X$. Prescribe
$\alpha\in H^r(X;L)$ and, in ranks three and four,
$\eta\in H^{r+4}(X;L)$. In rank three, if \eqref{eq:T} and
\eqref{eq:B} hold with $a=\rho_2\alpha$, one smooth embedding of a closed oriented
$(m-r)$-manifold realizes both coordinates in \eqref{eq:pt}. In rank four
it suffices that $\rho_3\eta=\PP_w\rho_3\alpha$. For $5\le r\le8$
every $\alpha$ is realized as the first coordinate. Homology groups
in negative degrees are zero.
\end{proposition}

\begin{proof}
The chosen classes provide a map \(g:X\to Q_r\) over the specified
\(b\), the equations supplying the null paths. Replace \eqref{eq:comparison}
by its vertical mapping path fibration. A point over \(z\in Q_r\)
is a point \(t\) in the same base fiber and a path there from \(j_r(t)\)
to \(z\). The endpoint map is a Serre fibration. To see this, first
lift the base homotopy in \(T_r\), then lift the square in \(Q_r\)
with the two path endpoints and the initial path prescribed, using the
relative homotopy lifting property for \((I,\partial I)\) with the
parameter disk. Each fiber is \(8\)-connected by
Lemma~\ref{lem:nine}. Pull back along \(g\) and extend a section cell
by cell, using a smooth triangulation of \(X\).
The argument also extends a prescribed initial lift over a subcomplex,
for instance the zero lift when \(g\) is the distinguished section
there. Forgetting the path gives \(h\) with \(ph=b\) and a homotopy
over \(b\) from \(j_rh\) to \(g\). It preserves the actual cohomology
classes with the chosen coefficient identifications. Apply
\eqref{eq:pt}.
\end{proof}

\begin{remark}
The normalization is necessary even on an oriented fiber. Replacing
the second coordinate by \(7V\) preserves both congruences, but at
the prime seven the degree-seven map in rank three becomes zero.
For example take the pole section of
\(S(\one\oplus(\one\oplus \mathcal L_{\R}))\) over
\(\CP^2\times S^2\), where \(c_1(\mathcal L)\) is pulled back from the
hyperplane class. Its second homology reading projects to the
generator in the \(S^2\) direction and cannot be seven times a class.
Also, a choice on oriented fibers alone does not fix a possible
two-torsion change upstairs. We have used the global class
\(p_1(\gamma_r)U\) throughout.
\end{remark}

\section{Eight mod-two coordinates for the ten-dimensional calculation}
\label{sec:detector}

The next two sections give a normal-bundle proof of the vanishing
theorem for a torsion integral lift of $w_2$ used in the circle
argument. The identity itself is \cite[Theorem~1.3]{CGU}.
It extends the spin case of Landweber and Stong \cite{LS}.
Here the calculation uses one mod-four operation on a homotopy
fiber and compares its restrictions to three Thom spaces over the
same product of projective spaces.
We first bound the dimension of the space of mod-two terms, then separate them by evaluation.

Write \(K=K(\Z,4)\), \(k=\F_2\), and let \(\rho\) denote mod-two
reduction. Let \(r>10\), \(d_0\ge r+48\), and let \(D\), a new space in this section, be the
homotopy pullback of \(w_2:G_r^+(\R^{d_0})\to K(k,2)\) and the
reduction \(K(\Z,2)\to K(k,2)\). Denote the plane on \(D\) by
\(\xi\), its integral two-class by \(b\), and its fourth
Stiefel--Whitney class by \(v\). Put \(a=\rho b\).
On \(K\times D\) write \(x\) for the integral four-class from \(K\),
\(g=\rho x\), and \(y=\Sq^2g\). Define
\begin{equation}
  E=\ker\big(H^{10}(K\times D;k)\longrightarrow H^{10}(D;k)\big),
\end{equation}
where \(D\) is the axis with zero four-class. Pullbacks from a
factor will usually be implicit. The eight classes used below are
\begin{equation}\label{row}
 (e_1,\ldots,e_8)=
 (a^3g,\ avg,\ g\Sq^2 v,\ a^2y,\ vy,\ ag^2,\ gy,\ \Sq^4 y).
\end{equation}

Let $p,q,t$ be the pullbacks of the positive hyperplane generators from
the respective factors of $P=\CP^2\times\CP^1\times\CP^4$. With the
product orientation $\int_P p^2qt^4=1$. We use the same letters for
their reductions.

Consider five complex lines with first Chern classes
\begin{equation}
                    p,\quad t-p,\quad q,\quad t-q,\quad -t.
\end{equation}
Remove the pair of lines numbered \((1,2)\), \((3,4)\) or
\((1,3)\), respectively. Let \(\xi_i\) be the sum of the remaining
three lines and a trivial real \((r-6)\)-plane. Each complex line
admits a classifying map to \(\CP^7\) by cellular approximation.
It therefore embeds as an oriented plane in \(\R^{18}\).
Thus \(\xi_i\) is classified in \(G_r^+(\R^{d_0})\). The sum \(b_i\)
of its three roots lifts \(w_2\), so the pair lifts to \(D\).
Choose such maps once and for all. In the three maps
\(f_i:P\to K\times D\) take the \emph{same} four-class \(pt\).
For \(z\in H^{10}(P;k)\) set
\begin{equation}
                 R(z)=\int_P(qt,\ pq,\ pt,\ t^2)\,z .
\end{equation}

\begin{theorem}\label{det}
The map \(z\mapsto(R(f_1^*z),R(f_3^*z))\) from \(E\) to \(k^8\)
is an isomorphism, and \eqref{row} is a basis. If the two output
blocks are \((A,B,C,D_0)\) and \((I,J,S,T)\), the coefficients of
the input in this basis are
\begin{align}
 c_5&=D_0,& c_7&=A+D_0,& c_8&=B+D_0,& c_3&=C+D_0,\\
 c_4&=J+S+B,& c_6&=I+J+A+B,& c_2&=T+D_0+c_6,& c_1&=S+c_2.
\end{align}
\end{theorem}

\subsection{The upper bound on the plane factor}
The Stiefel fiber of \(G_r^+(\R^{d_0})\to\BSO(r)\) is
\((d_0-r-1)\)-connected. Base change to the space of lifts preserves
the homotopy fiber, so in the range in question we may compute with
the corresponding spaces \(D_j\) over \(\BSO(j)\). The unit sphere
bundle of the universal \(j\)-plane gives \(D_{j-1}\to D_j\).
The space \(D_2\) is \(K(\Z^2,2)\), as the kernel of the difference
of the two reductions on \(\Z^2\) is free of rank two and the
difference is onto \(k\).

For the mod-two Thom class \(u\) one has \(\Sq^1u=0\) and
\(\Sq^3u=\Sq^1(au)=0\). Thus
\(\Sq^5u=\Sq^2\Sq^3u+\Sq^4\Sq^1u=0\).
In ranks three and five the mod-two Euler class vanishes. With
\(d_j(i)=\dim H^i(D_j;k)\), the Gysin sequence gives
\(d_{j-1}(i)=d_j(i)+d_j(i-j+1)\) in those two ranks and
\(d_j(i)\le d_{j-1}(i)+d_j(i-j)\) in all ranks.
Consequently the upper bounds in degrees \(0,2,4,6\) are
\begin{equation}
\begin{array}{c|rrrr}
 j&0&2&4&6\\ \hline
 2&1&2&3&4\\
 3&1&1&2&2\\
 4&1&1&3&3\\
 5&1&1&2&2\\
 j\ge6&1&1&2&3
\end{array}
\end{equation}
and the intervening odd groups vanish. Here \(d_j(2)=1\) for
\(j\ge3\), since the plane from one complex line, stabilized by
trivial directions, has nonzero \(a\).

\subsection{The upper bound on the four-class factor}
We give the short path-fibration calculation to make the dimension
estimate independent of a presentation of the full Steenrod algebra.
In the cohomological Serre sequence for the path space of
\(X=K(\Z,3)\), the fiber polynomial generator \(s\) of degree two
has \(d_3s=h\), the fundamental mod-two class of \(X\).
Every positive base class must die. The arrows into the bottom row
give
\begin{equation}
 \begin{aligned}
 H^4X&=0,& H^5X&=\langle j\rangle,&
 H^6X&=\langle h^2\rangle,\\
 H^7X&=0,& H^8X&=\langle hj\rangle,&
 \dim(H^9X/\langle h^3\rangle)&\le1.
 \end{aligned}
\end{equation}
Here all groups have coefficients \(k\), and brackets denote spans.
Indeed \(s^2\) survives to the fifth differential and supplies \(j\).
The possible seventh differential on \(s^3\) is excluded by
\(d_3s^3=hs^2\ne0\), which also removes the possible source
\(hs^2\) of a fifth differential to degree eight. In degree nine
the sole possible contribution beyond \(h^3\) is from \(s^4\).

Next take the path space of \(K\), with fiber \(X\). The first
possible differential is \(d_4h=g\). The product \(hj\) has
\(d_4(hj)=gj\), as \(H^2X=0\). Whenever \(j\ne0\), the class
\(gj\) is still nonzero on page four. Indeed products of the base
generator with fiber classes survive the earlier differentials by
connectivity and the Leibniz rule, and columns one and two are zero.
This excludes both a ninth differential from \(hj\) to degree nine
and a sixth differential from \(gj\) to degree ten. Likewise, if
\(h^3\ne0\), then \(d_4(h^3)=gh^2\ne0\).
Counting the remaining sources for the bottom row gives
\begin{equation}\label{low}
 \big(\dim H^i(K;k)\big)_{i=1}^{10}
 \le (0,0,0,1,0,1,1,1,0,2).
\end{equation}
In degree ten the sources still possible are
\(E_4^{6,3}\) and \(E_{10}^{0,9}\), each of dimension at most one.
K\"unneth and normalization therefore give
\begin{equation}
                 \dim E\le 3+2+1+2=8.
\end{equation}
The only possible bidegrees are \((4,6),(6,4),(8,2),(10,0)\).

\subsection{The evaluation matrix}
\begin{proof}[Proof of Theorem \ref{det}]
The first and third complementary bundles have integral
\((b_i,c_2(\xi_i))\) coordinates
\begin{equation}
               (0,\ q(t-q)-t^2),\qquad (t-p-q,\ pq-t^2).
\end{equation}
The notation \(c_2\) refers here to the three complex lines.
In both tests \(y=p^2t+pt^2\), and
\(\Sq^4 y=p^4t+pt^4=pt^4\), by Cartan and \(p^3=0\).
The operator \(\Sq^2\) is a derivation on these polynomials and
squares each root. In particular \(\Sq^2v\) is \(qt^2\) in the
first test and \(p^2q\) in the third.

Each term is divisible by \(p\). Since
\(p^3=q^2=t^5=0\), only \(p^2t^3,pt^4,pqt^3,p^2qt^2\) can occur.
Multiplication by the four entries of \(R\) singles out exactly
those monomials in that order. The columns of the mod-two matrix
are the evaluations of \eqref{row}. The upper block uses $f_1$, the lower $f_3$.
\begin{equation}\label{eq:detector-matrix}
 B=\left(\begin{array}{rrrrrrrr}
  0&0&0&0&1&0&1&0\\
  0&0&0&0&1&0&0&1\\
  0&0&1&0&1&0&0&0\\
  0&0&0&0&1&0&0&0\\ \hline
  1&1&0&1&1&1&1&0\\
  1&1&0&1&1&0&0&1\\
  1&1&0&0&0&0&0&0\\
  0&1&0&0&1&1&0&0
 \end{array}\right).
\end{equation}
For example, the first column in the lower block is the reduction modulo two of
\((-3,1,-3,6)\), by expanding \(pt(t-p-q)^3\).
Direct substitution gives the inverse in the theorem. The upper
bound now proves both assertions.
\end{proof}

\begin{remark}
The entries of $B$ are evaluations in $\F_2$. Lifting the polynomials
before evaluation depends on a choice of integral representatives for the
Steenrod squares. Invertibility follows from the displayed inverse over
$\F_2$.
\end{remark}

\section{The torsion Wu identity}\label{sec:wu}
We continue with $r>10$, and put $n=r+4$ and $d=r+10=n+6$.
All spaces in this section have based CW type. We use reduced cohomology
on the pointed Thom spaces.
For any coefficient ring in this section $\rho$ denotes reduction
to $k=\mathbb F_2$. Put $\iota:k\to\Z/4$, $\iota(1)=2$.

\subsection{A lift of the fourth square}
On the product of pointed Eilenberg--Mac Lane spaces
\begin{equation}
 \mathcal P=K(\Z,n)\times K(\Z/4,n+2)\times K(\Z/4,n+4)
\end{equation}
write $U,V,A$ for the three coordinate classes of this product.
This notation is local to the mod-four construction.
Form the homotopy fiber $\mathcal H$ of the map to $K(k,n+4)$
representing
\begin{equation}
                   \Sq^4\rho U+\Sq^2\rho V+\rho A .
\end{equation}
For a space $T$, call a triple of classes in these degrees and
coefficients compatible if the displayed sum is zero. A map into
$\mathcal H$ represents a compatible triple with a chosen nullhomotopy.
For a fixed triple the map is unique up to homotopy when
$\widetilde H^{n+3}(T;k)=0$, by the homotopy fiber sequence.
The space $\mathcal H$ is $(n-1)$-connected and $\pi_d\mathcal H=0$.

\begin{lemma}\label{lem:modfour}
There is a class $W\in H^d(\mathcal H;\Z/4)$ with
$\rho W=\Sq^4\rho V$. Its value is zero on maps from $S^d$.
On any space having the above uniqueness property, its value on
compatible triples is additive.
\end{lemma}

\begin{proof}
The mod-two reductions of all three classes have zero first square.
Apply $\Sq^2\Sq^1$ to the relation on $\mathcal H$. The Adem relations
give
\begin{equation}
 0=\Sq^2\Sq^5\rho U+\Sq^2\Sq^3\rho V
   =\Sq^6\Sq^1\rho U+(\Sq^5+\Sq^4\Sq^1)\rho V
   =\Sq^1\Sq^4\rho V .
\end{equation}
The last operation is the connecting homomorphism for
$0\to k\xrightarrow{\iota}\Z/4\xrightarrow{\rho}k\to0$.
Exactness gives $W$. Fix one such class throughout.
The vanishing on $S^d$ follows from $\pi_d\mathcal H=0$.

For additivity take abelian group models for the Eilenberg--Mac Lane
spaces. The failure of the classifying map of the relation to respect
addition strictly is zero on $\mathcal P\vee\mathcal P$. It factors
through $\mathcal P\wedge\mathcal P$, whose connectivity $2n-1$
exceeds $n+4$. A nullhomotopy relative to the wedge, followed by
addition of the null paths, gives a multiplication on $\mathcal H$
with a homotopy unit. Since $d<2n$, restriction to the wedge is
injective in degree $d$ on $\mathcal H\times\mathcal H$ with mod-four
coefficients. Hence $W$ is primitive. The uniqueness condition
identifies the sum of two lifts with any lift of the sum.
\end{proof}

\subsection{The universal error}
On $K\times D$, use the oriented plane bundle from $D$ with its
integral Thom class $u$. Write Thom products in the disk bundle pair.
The vanishing of $H^5(D;k)$ proved in Section~\ref{sec:detector} gives
a mod-four lift $\lambda$ of $v=w_4(\xi)$. We take
\begin{equation}
 (U,V,A,D')=
 \big(ux,ubx,u(\lambda x+x^2),u(b\lambda x+b^3x+bx^2)\big).
\end{equation}
The first entry is integral and the last three are mod four.
We claim that this is a compatible triple with a prescribed lift $D'$
of the fourth square of $\rho V$. Indeed, in mod-two cohomology,
\begin{equation}
\begin{aligned}
 \Sq^4(ug)&=u(vg+ay+g^2),&
 \Sq^2(uag)&=uay,\\
 \Sq^4(uag)&=u(avg+a^3g+ag^2).
\end{aligned}
\end{equation}
Here $u$ also denotes its reduction. By compatibility choose a map
to $\mathcal H$, write $W$ also for its pullback, and take a class
$\varepsilon$ in mod-two degree $d$ with $\iota\varepsilon=D'-W$.
Indeed $\rho(D'-W)=0$ and the same coefficient sequence gives
$\varepsilon$. Fix $\lambda$, the lift to $\mathcal H$ and $\varepsilon$
on the universal Thom space before taking any test pullback. On every space $T$ with
$\widetilde H^{n+3}(T;k)=\widetilde H^{d-1}(T;k)=0$, the pullback
depends only on the four entries. Indeed, the first vanishing makes
the map to $\mathcal H$ unique up to homotopy, and the second makes
$\iota$ injective in degree $d$. For any compatible quadruple on
such a $T$ write $\mathcal E(U,V,A,D')$ for this mod-two error.
It is additive by Lemma~\ref{lem:modfour}. In particular it is zero
on the zero quadruple.

\subsection{Keeping the same coefficients}
Let $i_0:D\to K\times D$ be the inclusion at $x=0$, and let
$\mathrm{pr}_D$ be the projection. For $e'=\Th^{-1}(\varepsilon)$ put
\[
 e=e'-\mathrm{pr}_D^*i_0^* e'\in E,\qquad e=\sum_{j=1}^8 c_j e_j.
\]
The coefficients come from this single class. They apply to all three
bundles and to every choice of the integral four-class on each bundle.

In fact the Thom
space of every \(\xi_i\) has vanishing groups in degrees \(n+3\)
and \(d-1\) by the odd cohomology vanishing of \(P\). The subtracted
term has zero input and gives zero there.

Take a map $M\to K\times D$ from a finite complex and pull back
$\xi$ to an oriented bundle $\eta$. Let $s:S^d\to\Th(\eta)$
be any pointed map. Suppose the pulled-back $b$ is torsion. The mod-four class \(\lambda\) lifts integrally on \(M\).
Indeed the integral Bockstein of \(\lambda\) on \(D\) is divisible
by all powers of two since \(H^5(D;k)=0\). Its image in the finitely
generated integral fifth cohomology of \(M\) is killed by four and
is infinitely two-divisible, hence zero. The pullbacks of \(D'\)
and \(ue_1\) to \(S^d\) vanish because both are reductions of
integral torsion classes. The operation $W$ on $S^d$ is zero,
as is the zero-axis correction. As $\iota$ is injective in top
degree on the sphere, $s^*(ue)=0$.
Write \(E_i=s^*(ue_i)\). The Thom identity, applied to the five
positive squares of degrees \(2,2,4,2,4\) on the successive classes
\(ug^2,ua^2g,uag,uvg,uy\), gives
\begin{equation}
  E_6=E_4+E_1=E_1+E_2+E_6=E_2+E_3+E_5=E_5+E_8=0.
\end{equation}
For the last square one uses
\(\Sq^2y=\Sq^3\Sq^1g=0\). Thus
\begin{equation}\label{two}
                 c_7 E_7+(c_3+c_5+c_8)E_8=0.
\end{equation}

\subsection{The three zero insertions}
Let \(\theta\) be the sum of all five lines and the same trivial
bundle. Write \(u_i,u_0\) for the Thom classes of \(\xi_i,\theta\),
respectively. The three maps that insert zero in the removed lines
satisfy \(j_i^*u_0=u_i G_i\) where
\begin{equation}
    (G_1,G_2,G_3)=(p(t-p),q(t-q),pq).
\end{equation}
The sums of the removed roots are \(h_1=h_2=t,\ h_3=p+q\).
Write $a_i=\rho b_i=t+h_i$ in mod-two cohomology. The comparison
for $j_i$ uses the orientations induced by the complex lines, ordered
in the same way as in their total sum. Moving any complex summand
past another preserves the real orientation.
Integral multiplication by these Euler classes has a common trace
because
\begin{equation}
    G_1\,q(t+p)=G_2\,pt=G_3\,t^2=pqt^2.
\end{equation}
In particular, if \(G_i z=G_i z_i\) and \(G_j z=G_j z_j\) for
mod-two degree-six classes, then
\(\phi(z_i)=\phi(z_j)\), where
\begin{equation}
                       \phi(w)=\int_P pqt^2 w .
\end{equation}
This trace takes the place of cancellation, since the Euler classes
in this truncated cohomology ring are zero divisors.

The odd cohomology of $P$ is zero, so $\mathcal E$ is additive
on all four test Thom spaces, including the one with rank $r+4$: in each case the two required groups
are Thom shifts of odd-degree groups on $P$. To determine $c_7$, polarize
in the reductions $z,z'$ of two integral four-classes on the same bundle.
This gives
\begin{equation}
 \mathcal E(0,0,\iota(u_i zz'),0)
      =u_i\big(c_7\Sq^2(zz')+a_i zz'\big).
\end{equation}
Indeed the mixed changes in \(A,D'\) are
\(\iota(u_i zz'),\iota(u_i a_i zz')\), and only \(e_7\)
has a mixed change, equal to $\Sq^2(zz')$ after inverse Thom
identification. The contribution of the fourth slot alone is its
unique preimage under $\iota$ when the other three entries vanish. Set
\(\mathcal E(0,0,\iota(u_0 t^2),0)=u_0 H\).
Taking \(z=\ell t,\ z'=mt\) for the two removed roots \(\ell,m\)
gives \(G_i H=G_i(c_7 h_i+a_i)t^2\).
Taking the common trace for $i=1,3$ gives
\[
 (c_7+1)\,\phi\bigl((t+p+q)t^2\bigr)=0,\qquad
 \phi\bigl((t+p+q)t^2\bigr)=1,\qquad c_7=1.
\]

For the balanced pair \(i=1,2\) let \(j\) denote the other index.
Set \(S=G_1+G_2-t^2=c_2(\theta)\) for the complex summand. Then
\(b_i=0\), \(v_i=G_j-t^2\) is an integral lift of \(w_4(\xi_i)\),
and \(S=G_i+v_i\). Define
\begin{equation}
                     \mathcal E(-u_0,0,u_0 S,0)=u_0 F .
\end{equation}
This is a compatible input by $\Sq^4\rho u_0=\rho(u_0 S)$,
since the second Chern class of the five-line sum equals $S$. In the test
with index \(i\) take \(x=-G_i\). Write the restriction of
\(\lambda\) as \(-v_i+\iota R_i\), where \(R_i\) is any corresponding
mod-two four-class. The first entry is \(-u_i G_i\) integrally and
the third is \(u_iG_i S+\iota(u_i G_iR_i)\). Thus the only mismatch
is a mixed term of the preceding type. Here every mod-two four-class
on $P$ lifts integrally, so we can use $G_i$ and an integral lift
of $R_i$ in the polarization. At $a_i=0$, $g=G_i$ the surviving
terms of \eqref{row} have coefficients $c_3,c_5,c_7,c_8$. Thus
\[
 e|_{i,g=G_i}=c_3G_i(tG_j)+c_5(G_j+t^2)tG_i
               +c_7tG_i^2+c_8(t^3G_i+tG_i^2).
\]
Here $\Sq^2v_i=tG_j$, $\Sq^2G_i=tG_i$ and
$\Sq^4(tG_i)=t^3G_i+tG_i^2$ modulo two. The mismatch contributes
$\Sq^2(G_iR_i)=G_i(\Sq^2R_i+tR_i)$. Adding these contributions gives
\begin{align}
 G_i F&=G_i B_i,\\
 B_i&=(c_3+c_5)tG_j+(c_7+c_8)tG_i+(c_5+c_8)t^3+
                \Sq^2R_i+tR_i.
\end{align}
The only monomial of \(R_i\) contributing to \(\phi(\Sq^2R_i+tR_i)\)
is \(pt\), and it contributes twice. Also
\(\phi(t(G_1+G_2))=1\). Hence \(0=\phi(B_1+B_2)\) gives
\begin{equation}
                      c_3+c_5+c_7+c_8=0.
\end{equation}
Together with \eqref{two} this proves \(E_7=E_8\).

\begin{theorem}\label{th:torsion}
On a closed oriented smooth ten-manifold with an integral torsion
lift of the actual tangent class $w_2(TM)$, every integral four-class
$x$ (torsion or not) satisfies
\begin{equation}
               \rho x\,\Sq^2\rho x+\Sq^4\Sq^2\rho x=0.
\end{equation}
\end{theorem}
\begin{proof}
Embed each connected component in \(\R^{r+10}\) for large \(r\).
Its oriented normal plane is classified in the chosen finite
Grassmannian by including \(\R^{r+10}\) in \(\R^{d_0}\). Its second
Stiefel--Whitney class is that of the tangent plane, so it lifts
to \(D\) with the chosen torsion two-class. Take \(s\) to be the normal
collapse. Its Thom evaluation is evaluation on the fundamental
class. Indeed the Thom image of a top class evaluates by
excision on a single small disk with the normal orientation. The
identity \(E_7=E_8\) therefore proves the formula on each component.
\end{proof}

\section{Descent along the determinant circle bundle}
\label{sec:circle}

\subsection{A signed angular coordinate}

Let $X$ again be the nine-manifold, $\lambda=\det TX$ equipped
with a metric, $B'=\one\oplus\lambda$ with orientation lattice $L$,
and
\begin{equation}
 p: D(B')\to X,\qquad \pi:Y=S(B')\to X,\qquad s(x)=(1,0).
\end{equation}
Orient a model disk by the trivial direction followed by a local
positive unit of $\lambda$, and orient its circle as the boundary.
Let $\tau\in H^2(D(B'),Y;p^*L)$ be the relative Thom class.
For $R=\Z$ or $\Z/m$ with $m>0$, set $L_R=L\otimes R$. Use
$\tau_R$ for its change of coefficients. Put
\begin{equation}
 \mathcal T_j(c)=p^*c\smile\tau_R,\qquad
 F_j=(-1)^j\mathcal T_j^{-1}\partial ,
\end{equation}
where $c\in H^j(X;L_R)$ and $\partial$ is the relative connecting
map on $H^{j+1}(Y;R)$. The Thom map uses the indicated order of
factors and the canonical pairing $L_R\otimes_R L_R\simeq R$.
Thus $F_j$ uses the base orientation before the fiber orientation.
In degree seven it is the negative of the boundary-first map
$\mathcal T_7^{-1}\partial$.

There is a unique integral class $\omega\in H^1(Y;\pi^*L)$
with $\partial\omega=\tau$ and $s^*\omega=0$.
Indeed the Euler class of $B'$ vanishes because it has a section
of unit length. Exactness first supplies a preimage of $\tau$,
and subtracting the pullback of its restriction gives the required
one. Any difference is a pullback and restricts to zero, so it vanishes.
In particular the period on the oriented circle is $+1$.
For the reduced class $\omega_R$ put
$J_j(c)=\pi^*c\smile\omega_R$. Extending the first factor over the disk
and taking the differential shows that
\begin{equation}
 \partial J_j(c)=(-1)^j\mathcal T_j(c),\qquad
 (s^*,F_j):H^{j+1}(Y;R)\ \xrightarrow{\ \cong\ }\
 H^{j+1}(X;R)\oplus H^j(X;L_R).
\end{equation}
The inverse sends $(b,c)$ to $\pi^*b+J_j(c)$. This isomorphism is
integral. The assertion follows from the pair exact sequence since
the two adjacent Euler maps vanish. It retains every torsion class.

On the orientation cover $\widehat X\to X$ the pullback of $Y$ is
$\widehat X\times S^1$. Its free diagonal involution acts by deck change
and complex conjugation. In a frame at the first vertex, a cochain with
coefficients in $L_R$ is a function on the lifted simplices that changes
sign under this involution. Ordinary cochains correspond to invariant
functions. This description works for every $m$.

Choose a real lift of the angle (in turns) at one point of each orbit
of the free diagonal involution. Use its negative at the other point,
and choose zero at the positive pole.

For each singular edge, lift its angular path
from the chosen initial value. The difference between the resulting
endpoint and the prescribed one is an integer. This defines a signed
cocycle $u$ on $\widehat X\times S^1$ which represents $\omega$,
as one checks by lifting a triangle and computing one circle period.
For a signed lifted $j$-cocycle $A$, the invariant product
$(-1)^j u\smile A$ represents $J_j$ of its class.
The order is the one given by integral graded commutativity.

Reduction applies the coefficient homomorphism simplex by simplex.
It commutes with sign transport, the coboundary and the
Alexander--Whitney cup product. On the oriented relative disk it sends
the integral generator to the generator over $R$. It therefore commutes
with the Thom isomorphism and with the connecting homomorphism, which
is computed by the coboundary of an extension. In particular
\begin{equation}
 \rho_m J_j=J_j\rho_m,\qquad \rho_m F_j=F_j\rho_m
\end{equation}
as maps on the actual cohomology groups. Surjectivity of coefficient
reduction on cohomology has not been used.

For the correction one can perform the necessary exchange even
before passing to cohomology. Take an ordinary integral four-cocycle
$B$ pulled back from $X$ and a signed three-cocycle $A$. Set
$H(\sigma)=u(\sigma_{04})B(\sigma)$ on lifted four-simplices.
The cocycle identities for $u,B$ give
\begin{equation}
 \dd H=B\smile u-u\smile B,\qquad
 \dd(H\smile A)=B\smile(u\smile A)-u\smile(B\smile A).
\end{equation}
Indeed on a five-simplex the two end faces of $\dd H$ use
$u_{15}=u_{05}-u_{01}$ and $u_{04}=u_{05}-u_{45}$, while all
terms with $u_{05}$ sum to zero. The primitive $H\smile A$ is
invariant and descends integrally. Thus, for $t=\beta_{\Z}w$,
\begin{equation}\label{eq:correction-interchange}
  J_7(t^2\alpha)=\pi^*(t^2)\smile J_3(\alpha).
\end{equation}
The signs in the cochain descriptions of $J_3$ and $J_7$ agree.
Neither this argument nor the disk sequence divides an integral
cohomology class by two.

\subsection{Descent for a prescribed class on the determinant circle}
\label{sec:polar-fixed}

Let $X$ be a closed connected smooth nine-manifold. Put
$L=\mathbb Z_{w}$, $w=w_1(TX)$ and $t=\beta_{\mathbb Z}w$.
For $z\in H_6(X;\mathbb Z)$ put $\alpha=\operatorname{PD}_X z\in H^3(X;L)$
and $a=\rho_2\alpha$. We use $\pi\colon Y\to X$, $s$, $J_j$ and $F_j$
from the determinant-circle construction. These maps use the orientation
of a local circle given by the real plane $(1,\det TX)$ and put the base
before the fiber. In degree seven $F_7$ is the negative of the boundary-first
map. The normalized integral angle restricts to zero on $s$. Write
\begin{equation}
  \gamma=J_3\alpha,\qquad
  g=\rho_2\gamma,\qquad
  D=\operatorname{Sq}^2+w^2\smile(-),\qquad
  B(a)=\operatorname{Sq}^4\operatorname{Sq}^2a+
                   w a\operatorname{Sq}^2a.
\end{equation}
Products with a letter from $X$ on $Y$ will suppress $\pi^*$.

\begin{proposition}
\label{prop:polar-fixed}
For every $\theta\in H^8(Y;\mathbb Z)$ set
\begin{equation}\label{eq:corrected-class}
 \eta=F_7\theta+t^2\smile\alpha\in H^7(X;L).
\end{equation}
The two equivalences below hold separately.
\begin{align}
 \rho_3\theta=\mathcal P^1\rho_3\gamma
  &\Longleftrightarrow
     \rho_3s^*\theta=0\ \text{ and }\
      \rho_3\eta=\mathcal P_w^1\rho_3\alpha, \label{eq:polar-third}\\
 \operatorname{Sq}^2\rho_2\theta=
        \operatorname{Sq}^4\operatorname{Sq}^2 g+g\operatorname{Sq}^2g
  &\Longleftrightarrow D\rho_2\eta=B(a). \label{eq:polar-second}
\end{align}
For fixed $\eta$ satisfying the two base equations, all lifts satisfying
both equations on $Y$ with this corrected fiber integral are
\begin{equation}
 J_7(\eta-t^2\alpha)+\pi^*c,\qquad
 c\in 3H^8(X;\mathbb Z).
\end{equation}
Exactly one has zero integral restriction to the chosen section.
\end{proposition}

\begin{proof}
The section splitting over $\mathbb Z$ and over each prime field gives
\begin{equation}
 x=\pi^*s^*x+J_jF_j x,\qquad F_jJ_j=1,\qquad s^*J_j=0 .
\end{equation}
Reduction commutes with $F_j$ and $J_j$. On the orientation cover of $X$,
the normalized angle is the ordinary degree-one class of the circle.
Its positive reduced powers vanish by instability. Cartan therefore gives
$\mathcal P^1(\rho_3 J_3\alpha)=J_7\mathcal P^1_w(\rho_3\alpha)$
after pullback to the induced cover of $Y$. Pullback there is injective
over $\mathbb F_3$, by transfer and invertibility of two. The base-first
sign is the same in degrees three and seven. Since $2t=0$, the correction
has zero mod-three reduction. The splitting now proves
\eqref{eq:polar-third}.

For the mod-two comparison put $u=\rho_2\omega\in H^1(Y;\F_2)$,
and let $\ell=\rho_2F_7\theta$.
A mod-two class $v$ lifted to an integral lattice with sign $w$ satisfies
$\operatorname{Sq}^1v=wv$. Indeed, after choosing frames at vertices,
the local integer coboundary of a lift differs from the untwisted one
by the change of sign on the first edge. Dividing by two and reducing
modulo two gives the twisted Bockstein formula
$\rho_2\beta_L(v)=\operatorname{Sq}^1v+wv$.
Use this for $u,a,\ell$ to obtain $u^2=wu$,
$\operatorname{Sq}^1a=wa$ and $\operatorname{Sq}^1\ell=w\ell$.
We have $g=u a$ and $\rho_2\theta=u\ell+\pi^*\rho_2s^*\theta$.
Since $X$ has dimension nine, $\operatorname{Sq}^2$ of the second
summand is zero. Consequently
\begin{equation}
 \operatorname{Sq}^2\rho_2\theta=uD\ell,\qquad
 \operatorname{Sq}^2 g=u d,\quad d=b+w^2a,\quad b=\operatorname{Sq}^2a .
\end{equation}
By Cartan, the right side upstairs is
$u(\operatorname{Sq}^4 d+w\operatorname{Sq}^3 d+w a d)$.
The Adem relation $\operatorname{Sq}^3\operatorname{Sq}^2=0$,
instability and $\operatorname{Sq}^1a=wa$ give
\begin{equation}
\begin{aligned}
 \operatorname{Sq}^4d&=\operatorname{Sq}^4b+w^4b,\\
 w\operatorname{Sq}^3d&=w^3a^2+w^6a,\\
 w a d&=w a b+w^3a^2 .
\end{aligned}
\end{equation}
Thus the coefficient of $u$ is $B(a)+w^4b+w^6a=B(a)+D(w^4a)$.
Since $\rho_2(t^2\alpha)=w^4a$, the equation is precisely
\eqref{eq:polar-second}. The cancellation of $u$ uses $F_9J_9=1$.
No injectivity in mod-two cohomology of a double covering occurs here.

Finally $s^*\theta$ is the only freedom left after specifying $F_7\theta$.
Exactness for multiplication by three says that its mod-three reduction
vanishes precisely for $s^*\theta\in3H^8(X;\mathbb Z)$. This proves the
last assertion, with full integral coefficients.
\end{proof}

\subsection{The integral lifting step}
\label{sec:polar-lifting}

Let $M$ be a closed connected oriented smooth ten-manifold and let
$b=\rho_2 v$ for $v\in H^4(M;\Z)$. If $w_2(TM)$ has a torsion integral
lift, Theorem~\ref{th:torsion} (equivalently \cite[Theorem~1.3]{CGU}) gives
\begin{equation}\label{eq:polar-W}
 \Sq^4\Sq^2 b+b\Sq^2 b=0.
\end{equation}
We use this identity only in one branch of the lifting argument.
The coefficient lemma applies more generally to finite CW complexes.

\begin{lemma}
\label{lem:polar-uct}
Let $p$ be a prime, $j\ge0$ and $K$ a finite CW complex. A class $y\in H^j(K;\mathbb F_p)$ admits
an integral lift if and only if it pairs trivially with reductions of all
torsion elements of $H_j(K;\mathbb Z)$. If $y$ pairs trivially with
reductions of \emph{all} elements of $H_j(K;\mathbb Z)$, it has a torsion
integral lift.
\end{lemma}

\begin{proof}
The Kronecker homomorphism of an integral cohomology class kills torsion.
Conversely, if the homomorphism $H_j(K;\mathbb Z)\to\mathbb F_p$ of $y$
kills torsion, it factors through a finitely generated free group.
Lift its values on a basis to integers and lift the resulting homomorphism
by the integral universal coefficient theorem. After subtracting the
reduction of this lift, one is left with a class in
$\operatorname{Ext}^1_{\mathbb Z}(H_{j-1}(K;\mathbb Z),\mathbb F_p)$.
The reduction map to this group from the corresponding integral Ext group
is onto. Apply the coefficient exact sequence and use
$\operatorname{Ext}^2_{\mathbb Z}(H_{j-1}(K;\mathbb Z),\mathbb Z)=0$,
which follows from a free resolution of length one. Naturality of universal
coefficients now supplies the remaining lift. The integral Ext group is
finite. If the initial homomorphism was zero, we can use just this torsion
lift.
\end{proof}

\begin{proposition}
\label{prop:polar-lifting}
Let $M$ be a closed connected oriented smooth ten-manifold. For every
$v\in H^4(M;\Z)$, with $b=\rho_2v$, there exists a class
$\theta\in H^8(M;\Z)$ satisfying
\begin{equation}\label{eq:common-lift}
 \rho_3\theta=\mathcal P^1\rho_3 v,\qquad
 \operatorname{Sq}^2\rho_2\theta=
 \operatorname{Sq}^4\operatorname{Sq}^2 b+b\operatorname{Sq}^2b.
\end{equation}
\end{proposition}

\begin{proof}
The untwisted rank-four criterion of \cite[Theorems~1.2(c) and~3.9]{CGU}
gives these equations. Applying its necessity and \cite[Theorem~1.1]{CGU}
to $v\cap[M]$ already gives existence on $M$. To exhibit a common lift,
start with the mod-three argument of \cite[Proposition~3.11]{CGU} in
dimension ten. Write any torsion
eight-dimensional homology class as
$\tau\cap[M]$ for $\tau\in\operatorname{Tor}H^2(M;\mathbb Z)$.
The first mod-three Wu identity and Cartan give
\begin{equation}\label{eq:odd-pairing}
 \begin{aligned}
 \big\langle\rho_3\tau\,\PP\rho_3v,[M]_3\big\rangle
 &=\big\langle\PP\rho_3(\tau v)-(\rho_3\tau)^3\rho_3v,[M]_3\big\rangle\\
 &=\big\langle\rho_3\bigl(\tau p_1(TM)v-\tau^3v\bigr),[M]_3\big\rangle=0.
 \end{aligned}
\end{equation}
For the sign, push the class $\rho_3(\tau v)$ to a sufficiently high
sphere. The pushforward itself vanishes by degree. The Thom formula on
its normal bundle $\nu$ contributes $\rho_3p_1(\nu)=-\rho_3p_1(TM)$
to its first power. The remaining Cartan term uses
$\mathcal P^1\rho_3\tau=(\rho_3\tau)^3$. Both integral top products
in the displayed formula are torsion and $H^{10}(M;\mathbb Z)=\mathbb Z$.
By Lemma~\ref{lem:polar-uct} an integral $\theta_0$ with the required
mod-three reduction exists.

The additive map $x\mapsto\operatorname{Sq}^2\rho_2 x$ from
$H^8(M;\mathbb Z)$ to $H^{10}(M;\mathbb F_2)\cong\mathbb F_2$
is either onto or zero. In the first case add $3x$ to $\theta_0$,
choosing $x$ to account for the discrepancy in the second equation.
In the second case the degree-two Wu formula for oriented manifolds gives
\begin{equation}
 0=\left\langle w_2(TM)\rho_2 x,[M]_2\right\rangle
 \qquad (x\in H^8(M;\mathbb Z)).
\end{equation}
Integral duality identifies $x\cap[M]$ with all integral two-cycle
classes. Apply the second part of Lemma~\ref{lem:polar-uct} to $w_2(TM)$.
This supplies a finite-order integral lift. Equivalently, $TM$ admits a
$\mathrm{Spin}^c$ structure whose determinant line has a trivialized positive tensor power, as in
\cite[Definition~4.1]{CGU}. Formula~\eqref{eq:polar-W} now gives the
second equation for $\theta_0$.
\end{proof}

The torsion hypothesis in \eqref{eq:polar-W} can be seen on
$\CP^2\times\CP^3$. With $h,k$ the hyperplane classes, $w_2=\rho_2 h$
has an integral lift and $H^2$ is torsion-free. For $b=\rho_2(hk)$,
Cartan's formula gives $b\Sq^2b=\rho_2(h^2k^3)\ne0$ and
$\Sq^4\Sq^2b=0$.

\begin{proof}[Proof of Proposition~\ref{th:pair}]
Necessity was proved on the relative Thom space. Sufficiency is
Proposition~\ref{prop:adequate}. To obtain a solution observe that
the stable tangent identity
$TY\oplus\mathbb R\cong\pi^*(TX\oplus\mathbb R\oplus\det TX)$
gives $w_1(TY)=\pi^*(w+w)=0$. The sphere bundle of a metric plane
bundle over the closed smooth $X$ is a closed smooth ten-manifold. Both
base and fiber are connected, so $Y$ is connected. Choose an orientation
and apply Proposition~\ref{prop:polar-lifting} to $M=Y$ and
$v=\gamma=J_3\alpha$. Its solution $\theta$ satisfies
$\rho_3s^*\theta=s^*\PP\rho_3\gamma=0$. Proposition~\ref{prop:polar-fixed}
therefore gives $\eta=F_7\theta+t^2\alpha$ satisfying both base equations.
In the adjustment by $3x$ only $\theta$ varies. Proposition~\ref{prop:adequate}
realizes this pair by one embedding, and twisted integral duality gives
$i_*[N]=\alpha\cap[X]=z$.
At a point of $N$ the local model is that of Figure~\ref{fig:normal-disk}.
\end{proof}

\begin{example}\label{ex:correction}
The correction can affect every solution on the circle bundle.
Take $X=\RP^6\times\RP^2\times S^1$ with mod-two degree-one generators
$x,y,\ell$ in the indicated order. Let $z$ be the class of the product
of the two real projective hyperplanes and one point of the circle.
Both hyperplanes are orientable. The first fundamental class maps to
the generator of $H_5(\RP^6;\Z)=\Z/2$, and the second maps to that
of $H_1(\RP^2;\Z)=\Z/2$. Their tensor product is nonzero by K\"unneth.
Thus $z$ has order two and $a=xy\ell$. Here
\begin{equation}\label{eq:correction-example}
 \begin{aligned}
 w&=x+y, & w_2(TX)&=x^2+xy+y^2,\\
 w^4a&=x^5y\ell, & D(w^4a)&=w_2(TX)w^4a=x^6y^2\ell\ne0.
 \end{aligned}
\end{equation}
In particular $D\rho_2(t^2\alpha)\ne0$. We have
$\Sq^2a=x^2y^2\ell$ and $B(a)=0$, and $\rho_3\alpha=0$.
Hence $\eta=0$ solves both equations. The indicated embedding indeed
has $p_1(\nu)=0$, since its normal bundle is the sum of the two
tautological lines and one trivial line, and the complexification of
the line from $\RP^1$ is trivial. By Proposition~\ref{prop:polar-fixed},
for \emph{every} circle-bundle solution $\theta$ the uncorrected integral
$F_7\theta$ fails \eqref{eq:B}.
\end{example}

\section{All positive codimensions and a sharp example}\label{sec:threshold}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Assume first that $X$ is connected. In codimensions one and two we use
\cite[Theorem~5.5(i)]{GJS}. In codimension $r\ge3$ part~(ii) of that
theorem gives the primary criterion through dimension $r+5$.

If \(q=0\), represent an integral zero-cycle by distinct signed points.
Any repetitions can be separated in a chart with the coefficient
generators transported inside the chart. Now put \(r=m-q>0\).

For \(r=1\) the compactification of a real line with character
\(w\) is a pointed circle bundle with fiber \(K(\Z,1)\)
and the sign action. Its vertical homotopy classes of sections are
\(H^1(X;\Zl)\). This follows by the cellular cochain description,
or by taking local real lifts of circle-valued sections with the
specified sign. The relative class of the zero section evaluates
to a generator on each compactified line. Smooth a section in
the desired class and take a transverse inverse image of zero.
Its normal orientation character is \(w\), and the supported
Thom identity gives the prescribed integral class.
For $r=2$ use $O(2)=SO(2)\rtimes C_2$. Its determinant fibration
over $BC_2$ is the associated $BSO(2)=K(\Z,2)$-bundle with conjugation
acting by sign. The split homomorphism gives the plane
$\one\oplus\det TX$ as section, with zero Euler class. The universal
twisted Euler class restricts on $BSO(2)$ to a generator, with sign
fixed by the complex orientation. It therefore classifies planes over
the chosen sign map with the determinant identified, by the same
cellular description. Represent the classifying map in a finite
Grassmannian and smooth it, carrying the determinant identification along
the homotopy. The resulting smooth plane bundle has twisted Euler class
$\PD_X z$. Take the zero set of a smooth transverse section. Its normal
orientation lattice is $L$, and the Thom cap identity gives $z$.

For \(r=3,4\) choose the two coordinates of
Proposition~\ref{prop:adequate}. In the case \((r,m)=(3,9)\)
use Proposition~\ref{th:pair}. Otherwise the only question is the
integral lift of \(\PP_w\rho_3\PD_X z\).
Its Bockstein is killed by three and belongs to
\(H^{r+5}(X;\Zl)\). Here \(r+5\ge m\). This group is zero above
the dimension and is \(H_0(X;\Z)\) in the top dimension, which
has no three-torsion. So the lift exists, and the mod-two relation
in rank three below dimension nine is automatic. For \(5\le r\le8\)
the last assertion of Proposition~\ref{prop:adequate} applies.
In particular $q=3$, $m=9$ gives $r=6$, covered by this last case.
This answers the printed Question~6.7 of \cite{GJS}. A compact smooth manifold
has finitely many connected components, which are open and closed.
Ordinary integral homology is the direct sum of their homology groups.
Take the disjoint union of the oriented embedded representatives on
the components; this is a compact smooth embedded representative of
the given class in the whole manifold. The construction on a connected
component works also when its orientation character is trivial,
so an orientable component causes no exception.

For the upper bound use the example of \cite[Example~6.5]{GJS}.
Set $L_j=L_j(3)=S^j/C_3$, where a primitive cube root acts by scalar
multiplication. The starting example on $Y'=L_7\times L_3$ is due to
Bohr, Hanke and Kotschick, as recalled in \cite[Example~6.3]{GJS}.
Put $X_{10}=Y'\mathbin{\#}\RP^{10}$ and choose the removed ball on the
projective side disjoint from a linear $\ell=\RP^1$. Its normal bundle
in $\RP^{10}$ is nine copies of the tautological line on $\ell$.
Since $T\ell$ is trivial, $\langle w_1(TX_{10}),[\ell]_2\rangle=1$.
Thus the connected sum is a closed connected nonorientable smooth
manifold.

Let $s_i$ be the degree-one mod-three generators from the two
lens spaces and $t_i=\rho_3\beta_3s_i$, where $\beta_3$ denotes
the integer coefficient boundary. The lens space $L_{2a+1}$ is
the circle bundle of a line of first Chern class $\pm3h$ over
$\CP^a$. Its integral Gysin sequence shows that $\beta_3s_i$
generates the cyclic degree-two group of order three.
Over $\F_3$ the Euler map is zero. The degree-one class integrates
to a unit and the pullbacks of the powers of $h$ through $h^a$
are nonzero. Thus, by graded commutativity and K\"unneth,
$s_i^2=t_1^4=t_2^2=0$ and $t_1^3t_2\neq 0$. For
$u=\beta_3(s_1s_2)\in H^3(Y';\Z)$ we obtain
\begin{equation}\label{eq:lens-power}
 \rho_3u=t_1s_2-s_1t_2,\qquad
 \PP\rho_3u=t_1^3s_2,\qquad
 \rho_3\beta_3\PP\rho_3u=t_1^3t_2\ne0 .
\end{equation}
The first equality uses the mod-three Bockstein derivation.
The second uses Cartan and instability. The last also uses
$\rho_3\beta_3 t_i=0$.

Write $P=Y'\setminus\operatorname{int}D^{10}$ and
$Q=\RP^{10}\setminus\operatorname{int}D^{10}$. Join their boundaries by
$S^9\times[-1,1]$. Extending each side a little past the middle of the
collar gives an open cover whose intersection retracts onto $S^9$.
Trivialize $\Oo_{X_{10}}$ on $P$ using the lens-product orientation.
Puncturing either summand preserves cohomology in degrees three and eight;
in these degrees Mayer--Vietoris identifies restriction with a direct-sum
isomorphism. Thus there is a unique $\alpha_{10}\in H^3(X_{10};\Oo_{X_{10}})$
restricting to $(u|_P,0)$.
Figure~\ref{fig:lens-collar} shows the two restrictions of $\alpha_{10}$ across the collar.

\begin{figure}[!htb]
\centering
\includegraphics[width=150mm]{figures/Fig-2-Sharp-Dimension-Ten.pdf}
\caption[The known order-three seven-class in dimension ten]{The collar $S^9\times[-1,1]$ joins $P$ and $Q$. The projective line
$\ell=\RP^1\subset Q$ avoids the removed ball. Cutting it at one point displays
the reversal of a normal line. The restrictions $(u|_P,0)$ determine
$\alpha_{10}$, dual to the nonrealizable order-three class $z_{10}\in H_7(X_{10};\Z)$ of Grant,
Jung and Schutte \cite[Example~6.5]{GJS}. With Theorem~\ref{th:main},
this gives ten as the least ambient dimension of failure in positive codimension.}
\label{fig:lens-collar}
\end{figure}

More generally the direct-sum assertion is valid
in degrees $1\le i\le8$; for degree one the restriction from the
oriented punctured summand onto $H^0(S^9;\Z)$ is surjective.
In degree zero the unreduced assertion need not hold
($H^0(X_{10};\Oo_{X_{10}})=0$). Only degrees three and eight
are used here.
The class $z_{10}=\alpha_{10}\cin[X_{10}]$ therefore has exact
order three in $H_7(X_{10};\Z)$. Its primary obstruction satisfies
\begin{equation}
 \beta_{\Oo_{X_{10}},3}\PP_{w_1(TX_{10})}\rho_3\alpha_{10}
        \ne 0\quad\text{in } H^8(X_{10};\Oo_{X_{10}}).
\end{equation}
More precisely, in the indicated two summand restrictions the class is
\begin{equation}
 \left((\beta_3 s_1)^3\beta_3 s_2,\ 0\right).
\end{equation}
\newpage
Indeed $t_1^3$ lifts integrally to $(\beta_3 s_1)^3$ of even degree.
The coefficient boundary of $t_1^3s_2$ is therefore the product of
this lift with $\beta_3s_2$. Its reduction is nonzero and the
integral obstruction has exact order three. For an embedded representative,
\eqref{eq:thomthree} on its normal bundle gives an integral lift
of the reduced power, a contradiction. This reproduces the obstruction of \cite[Example~6.5]{GJS}
and completes the proof.
\end{proof}

\section*{Acknowledgments}
The work of Grant, Jung and Schutte and of Crowley, Grant and Upmeier
motivated this investigation. We used OpenAI ChatGPT and Codex
for mathematical exploration, proof review and manuscript preparation.

\end{document}